\documentclass[10pt,a4paper]{article}
\usepackage[a4paper,textwidth=14cm,textheight=22.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage{fvextra}
\usepackage{float}
\usepackage{xcolor}
\usepackage{newunicodechar}
\usepackage[hidelinks]{hyperref}
\floatstyle{plaintop}
\newfloat{listing}{tbp}{lol}
\floatname{listing}{Listing}
\fvset{fontsize=\small,breaklines=true,frame=lines}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{ₐ}{\textsubscript{a}}
\newunicodechar{ₗ}{\textsubscript{l}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{𝓞}{\ensuremath{\mathcal{O}}}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}

\newcommand{\N}{\mathbb Z_{\ge0}}

\newcommand{\cP}{\mathcal P}

\newenvironment{paperquote}[1]{\begin{quote}\small\renewcommand{\theequation}{#1}}{\end{quote}}
\makeatletter
\DeclareRobustCommand{\_}{\ifmmode\nfss@text{\textunderscore}\else\textunderscore\allowbreak\fi}
\DeclareRobustCommand{\hash}[1]{\hash@#1\@nil}
\def\hash@#1{\ifx#1\@nil\else#1\allowbreak\expandafter\hash@\fi}
\makeatother
\title{Formalizing the interpolation lemma of the openai/math Landau--Siegel paper and substituting it into a Comparator-accepted proof}
\author{Joseph M. Reilly \\ Northeastern University}
\date{}
\begin{document}
\maketitle
\begin{abstract}
OpenAI's openai/math release includes a Lean formalization of ``Uniform exclusion of Landau--Siegel zeros'' (OpenAI, October 1, 2026).
Its Comparator challenge has two checked theorems, whose statements we prove equivalent in Lean.
OpenAI proves them by two routes, neither through the paper's proof of Lemma 3.
The catalogued main result, exists\_absolute\_real\_zero\_gap, gets its spanning step from a local B\'ezout argument and does not use OpenAI's Corollary 4 theorem.
The second theorem, dirichletRealZeroBound\_proof, proves Corollary 4 by a multiplicity estimate.
We formalized the paper's proofs of Lemma 3 and Corollary 4 in Lean.
By reading, the Lean statements match the paper's, and the declarations use only the axioms propext, Classical.choice and Quot.sound.
A +2/-1 substitution puts the paper's Corollary 4 into dirichletRealZeroBound\_proof.
Comparator accepts the result with both kernels at openai/math fd4aeeb under a deny list of all 45 socket address families, and that theorem's closure no longer contains the three named OpenAI lemmas.
Our replay of the corpus agrees with an independent replay on all 402 configurations where both have a verdict.
\end{abstract}

\section{Introduction}\label{sec:intro}

OpenAI's openai/math repository publishes mathematical manuscripts together with Lean formalizations and Comparator challenges; we use it at commits adc7f12 and fd4aeeb \cite{openai-math-adc7f12,openai-math-fd4aeeb}.
The manuscript ``Uniform exclusion of Landau--Siegel zeros'' (OpenAI, October 1, 2026) \cite{openai-siegel-2026} states as its Theorem 1 that there is an absolute constant c > 0 such that every real zero beta in (0,1) of every primitive nonprincipal real Dirichlet L-function of conductor q >= 3 satisfies (1 - beta) log q >= c.
Comparator's README \cite{comparator} states that for each listed theorem it guarantees three things: the theorem proves the statement given in the challenge, uses no more axioms than permitted, and is accepted by the Lean kernel.
Comparator can also pass the solution export to an external kernel; we used nanoda \cite{nanoda-lib}, at the official build 3a24072, as the second kernel.

Acceptance shows that a Lean proof of the Lean statement exists, using only the permitted axioms.
It does not show that the Lean proof follows the paper's argument: in the case studied here, both accepted OpenAI proofs obtain the paper's spanning step by other means (Section~\ref{sec:gap}).
Bastounis, Circelli and Hansen \cite{bastounis2026} argue that a Lean check of an AI autoformalisation need not certify the natural-language proof, and show for OpenAI's Navier–Stokes formalisation that the Lean proof does not correspond to the natural-language proof.
Their Section 1 states that they make no claims about the correctness of OpenAI's natural-language proof.

We find that the challenge has two checked theorems, with equivalent statements, and that OpenAI proves them by two routes.
OpenAI's catalogued main result, exists\_absolute\_real\_zero\_gap, gets its spanning step from a local B\'ezout statement, through a zero test with Corollary 4's bounds, and does not use OpenAI's Corollary 4 theorem.
The second theorem, dirichletRealZeroBound\_proof, proves Corollary 4 as actual\_biquadratic\_rectangle\_span by a multiplicity estimate, uniform\_rectangular\_multiplicity.
So neither route goes through the paper's proof of Lemma 3.

Our contributions are these.
\begin{itemize}
\item Statement faithfulness of the four family-003 challenges, by reading the Lean statements against the papers' texts, with Lean lemmas showing the SiegelZeros challenge is not vacuous (Section~\ref{sec:faithfulness}, with the reasoning behind each reading in Tables~\ref{tab:points-SiegelZeros}--\ref{tab:points-HeckeSevenEighths}).
\item Lean proofs of the paper's Lemma 3 and Corollary 4, with statements that match the paper's and only the standard axioms (Section~\ref{sec:lemma3}).
\item A reroute of dirichletRealZeroBound\_proof through that Corollary 4, accepted by Comparator with both kernels (Section~\ref{sec:reroute}).
\item A replay of the openai/math corpus as context, compared with an independent replay (Section~\ref{sec:corpus}).
\end{itemize}

We do not claim the following.
\begin{itemize}
\item Nothing about the paper's analytic arguments, nor about either OpenAI route beyond its spanning step.
\item No specialist review of the mathematics: no specialist in analytic number theory or transcendence has reviewed it.
\item Statement faithfulness rests on reading, by the author, with the reasoning recorded row by row.
\item The reroute changes one of the two checked theorems; OpenAI's main result is untouched.
\item The separate copy of this code in namespace OAI.Erdos970, loaded by 3 configurations, is outside our scope.
\item For an explicit value of the constant we point to the note docs/effectivity/note-v2.pdf in the reviewer-packet-v3 archive \cite{zenodo-23523697} and to \cite{arxiv-2610-15483}, and make no claim about it here.
\end{itemize}

Rerouting OpenAI's main result through the paper's Lemma 3 would require a bridge from Lemma3.rectangle to ActualCutoffSpanning; we leave this open.

The paper is organized as follows.
Section~\ref{sec:background} describes Comparator, nanoda, the challenge and the paper's lemmas.
Section~\ref{sec:faithfulness} reads the four challenge statements against the papers.
Section~\ref{sec:gap} describes OpenAI's two formal routes.
Section~\ref{sec:lemma3} gives the Lean proofs of Lemma 3 and Corollary 4.
Section~\ref{sec:reroute} reports the reroute.
Section~\ref{sec:corpus} places it in the corpus replay.
Section~\ref{sec:threats} lists threats to validity, Section~\ref{sec:artifacts} the artifacts, and Section~\ref{sec:ai} the use of AI tools.

\section{Background}\label{sec:background}

\subsection{Comparator and nanoda}

Comparator's README at commit d03acab \cite{comparator} states three guarantees for each listed theorem of a solution: that it proves the same statement as provided in the challenge, that it uses no more axioms than listed in permitted\_axioms, and that it is accepted by the Lean kernel.
The same README states that external kernels registered in external\_kernels are given a file containing the solution export.
According to Comparator's and lean4export's READMEs at the pinned commits, both kernel checks depend on the Lake build of the solution in a landrun sandbox, on the lean4export export of the solution, and on Comparator's own statement and axiom checks.
By the same READMEs, only the Lean kernel's check replays the solution environment inside the Comparator process, and only nanoda's check runs as a separate process given a file containing the solution export and a nanoda-style config.json.
Comparator's README states the guarantees under six assumptions, among them that ``The Lean kernel is correct (with `external\_kernels` this can be reduced to "At least one of the Lean kernel or the `external\_kernels` is correct")''.
nanoda's README at commit 3a24072 \cite{nanoda-lib} states that nanoda\_bin takes one argument, a JSON configuration file, and reads an export file created by lean4export.

All runs used Lean 4.34.1 (5045d005), Mathlib d13f23b, Comparator v4.34.0 d03acab and lean4export v4.34.0 076e8e5 \cite{lean4,mathlib,comparator,lean4export}.
The full commits are \hash{d03acab154d269c06e60e4de7e4cc85deebff94b} for Comparator and \hash{076e8e57707e813375e8f9da8bf989799ace9680} for lean4export.
The official nanoda is 3a24072; f67473b, 37cb87b and 37cb87b with nealmcb's patch at 64 MiB are unofficial builds, reported separately.

\subsection{The challenge}

The SiegelZeros challenge file has sha256 \hash{bedaac0248a641910f79a380d9702d82c6bfbbfd3760a69d27c72c5d8fb136ce}, and it is unchanged between adc7f12 and fd4aeeb.
Its config has Comparator check two theorems, OAI.SiegelZeros.WeightedTorusJets.exists\_absolute\_real\_zero\_gap and OAI.SiegelZeros.WeightedTorusJets.dirichletRealZeroBound\_proof.
Section~\ref{sec:faithfulness} quotes both statements, and Section~\ref{sec:gap} gives the Lean proof that they are equivalent.

\subsection{The paper's lemmas}

The paper \cite{openai-siegel-2026} states its Theorem 1 at refs/siegel-paper.tex:66-73, Lemma 2 at 181-194, Lemma 3 at 252-267, Corollary 4 at 410-420, Lemma 6 at 517-524 and Lemma 7 at 598-604.
The paper numbers all of these with one counter, so the result between Corollary 4 and Lemma 6 is Remark 5.
Lemma 2 gives a prime-sum bound for X >= 3 and a lower bound for the mass of primes with chi(p) = -1.
Lemma 3 states that, for a surjective linear map A from C\textasciicircum4 to C\textasciicircum3 whose kernel is spanned by a vector with Q-linearly independent coordinates, evaluation at A n for n in E\_N is surjective from P\_t under the budget (3.1).
The paper cites Fischler \cite{fischler2005} as [Fischler, Theorem 1.1 and Lemma 1.3] at refs/siegel-paper.tex:155.
Corollary 4 states that, under the hypotheses of Lemma 3, the monomial rows with alpha\_j <= T\_j span C\textasciicircum(E\_N).
Lemma 6 bounds the exponent sums S\_1 and S\_2, and Lemma 7 states the divisibility of Delta by p\textasciicircum(E\_p) for every admissible prime p.

\section{Statement faithfulness}\label{sec:faithfulness}

We read four Comparator challenge statements of family 003 against the paper statements they encode: SiegelZeros, QuasiRiemannHypothesis, DirichletSevenEighths and HeckeSevenEighths.
Each finding rests on reading the Lean statement against the paper's text, so each is INFERRED.
Table~\ref{tab:faithfulness} gives each challenge file's sha256 at openai/math fd4aeeb, the finding, and the record of the reading.

\subsection{The SiegelZeros challenge}

The SiegelZeros challenge file has sha256 \hash{bedaac0248a641910f79a380d9702d82c6bfbbfd3760a69d27c72c5d8fb136ce}, and it is unchanged between adc7f12 and fd4aeeb.
Listing~\ref{lst:siegel-challenge} quotes its two theorems.
By reading the Lean statement against the paper's text, the challenge statement matches the paper's Theorem 1, with the hypotheses primitive, nonprincipal, real, q >= 3 and beta in (0,1).
The type of each solution theorem equals the type of the challenge theorem.

\begin{listing}[tbp]
\caption{The SiegelZeros challenge, lean/ComparatorChallenges/SiegelZeros.lean:8-14 and 19-25 (openai/math fd4aeeb; file sha256 bedaac02\ldots, unchanged since adc7f12).}\label{lst:siegel-challenge}
\begin{Verbatim}
theorem exists_absolute_real_zero_gap :
    ∃ c : ℝ, 0 < c ∧
      ∀ (q : ℕ) [NeZero q], 3 ≤ q →
      ∀ χ : DirichletCharacter ℂ q,
        χ.IsPrimitive → χ ≠ 1 → (∀ a : ZMod q, (χ a).im = 0) →
        ∀ β : ℝ, 0 < β → β < 1 → χ.LFunction (β : ℂ) = 0 →
          c ≤ (1 - β) * Real.log (q : ℝ) := by
\end{Verbatim}
\begin{Verbatim}
theorem WeightedTorusJets.dirichletRealZeroBound_proof :
    ∃ c : ℝ, 0 < c ∧ ∀ (q : ℕ) [NeZero q], 3 ≤ q →
      ∀ χ : DirichletCharacter ℂ q,
        χ.IsPrimitive → χ ≠ 1 → (∀ a : ZMod q, (χ a).im = 0) →
        ∀ β : ℝ,
          (0 < β ∧ β < 1 ∧ DirichletCharacter.LFunction χ (β : ℂ) = 0) →
            c ≤ (1 - β) * Real.log (q : ℝ) := by
\end{Verbatim}
\end{listing}

The paper states its Theorem 1 at refs/siegel-paper.tex:66-73.
Its text, lines 67-72, reads:
\begin{paperquote}{1.1}
There is an absolute constant $c>0$ such that every real zero
$\beta\in(0,1)$ of every primitive nonprincipal real Dirichlet
$L$-function of conductor $q\ge3$ satisfies
\begin{equation}\label{eq:main}
 (1-\beta)\log q\ge c.
\end{equation}
\end{paperquote}

Four Lean lemmas show that the hypotheses of the challenge can be met and what the statement specialises to.
NonVacuity.hypotheses\_satisfiable proves that for every odd prime $p$ the quadratic character mod $p$ satisfies all hypotheses of the challenge ($q = p \ge 3$, primitive, nonprincipal, real).
NonVacuity.quadChar\_LFunction\_eq\_LSeries proves that the L-function of the quadratic character equals its Dirichlet series for $\operatorname{Re} s > 1$.
NonVacuity.quadChar\_LFunction\_one\_ne\_zero proves $L(1, \chi_p) \ne 0$ for the quadratic character mod an odd prime $p$.
NonVacuity.specialization proves that the challenge theorem specialises to an explicit statement about the quadratic characters.
Each of the four depends on the axioms [propext, Classical.choice, Quot.sound].
\footnote{The lemmas are in lean-checks/NonVacuity.lean, LF sha256 \hash{b9fae4da5517a97da50d3fdb5356329f03f00b7ab935a448a999b2c59b24d9f9}.
They were compiled as checker via sudo -u checker, with no systemd-run unit and no address-family filter.
}

\subsection{The three 7/8 challenges}

The other three challenges encode the main theorem of the 7/8 paper, ``The Quasi-Riemann Hypothesis'' \cite{openai-qrh-2026} (\texttt{\textbackslash date\{30 September 2026\}}, author OpenAI), whose paper.pdf has sha256 \hash{8fe93046f8cf5ef1ba5969c89addc02d76311adc4ee907509ff9cd96f7ec99e7} at both adc7f12 and fd4aeeb.
Lines 107-110 of its build/paper.tex read:
\begin{paperquote}{}
Every finite-order Hecke $L$-function over
$F=\mathbb Q(\sqrt{-3})$ has no zero in $\Re s>7/8$.
The same holds for every Dirichlet $L$-function, including $\zeta(s)$.
A pole at $s=1$ for a principal character is allowed.
\end{paperquote}

Listing~\ref{lst:78-challenges} in Appendix~\ref{app:78-listings} quotes the three challenge statements.

By reading each Lean statement against the paper's text, all three match the paper statement; the QuasiRiemannHypothesis finding carries the qualification ``except s = 1, covered by Mathlib's junk value''.
The HeckeSevenEighths finding rests on a ruling about the L-function row and on one INFERRED identification.
The Lean sub-claims of these readings (non-vacuity, series identities, holomorphy) come from a separate statement-check build.
All 34 \texttt{\#print axioms} outputs of that build are exactly [propext, Classical.choice, Quot.sound].
That build ran as checker via sudo -u checker, with no systemd-run unit and no address-family filter.
\footnote{The four statement audits were also posted publicly on \cite{grwtsk-29}, at 2026-10-20T16:56:00Z.
}

\begin{table}[tbp]
\caption{The four family-003 challenge statements. File sha256 at openai/math fd4aeeb; finding and reading record as in the ledger. Every finding is INFERRED, by reading the Lean statement against the paper's text.}\label{tab:faithfulness}
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
challenge & finding & reading \\
\midrule
QuasiRiemannHypothesis & MATCH (except s = 1, covered by Mathlib's junk value) & Read by J. Reilly, 2026-10-27: MATCH \\
\multicolumn{3}{@{}l}{\scriptsize\texttt{065f8c9a01d28db78c8b1bfc5083b535082a2d2aac2230d563f98b8caa812cc5}} \\
DirichletSevenEighths & MATCH & Read by J. Reilly, 2026-10-27: MATCH \\
\multicolumn{3}{@{}l}{\scriptsize\texttt{8fb13ad977bca104591fcbc6ef01a58496e7385053c9b1445f95749afc0eff54}} \\
HeckeSevenEighths & MATCH (each nonzero ideal of O has exactly six generators, on which chi and the norm are constant) & Read by J. Reilly, 2026-10-27: agree \\
\multicolumn{3}{@{}l}{\scriptsize\texttt{cb5e404fa65a502c0a9006b9ad45c28914feb79e4b7b1ffcf05e4af82ed0cfc2}} \\
SiegelZeros & MATCH & Read by J. Reilly, 2026-10-27: MATCH \\
\multicolumn{3}{@{}l}{\scriptsize\texttt{bedaac0248a641910f79a380d9702d82c6bfbbfd3760a69d27c72c5d8fb136ce}} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Reasoning behind the readings}

Table~\ref{tab:points-SiegelZeros} lists the reasoning points behind the SiegelZeros reading, one ledger row per point; Tables~\ref{tab:points-QuasiRiemannHypothesis}--\ref{tab:points-HeckeSevenEighths} in Appendix~\ref{app:reasoning} list those for the three 7/8 challenges.
Each point is INFERRED, by reading the Lean statement against the paper's text, and each is marked Read by J. Reilly, 2026-10-27: agree.

\begin{table}[!htbp]
\caption{Reasoning points behind the SiegelZeros reading. INFERRED; Read by J. Reilly, 2026-10-27: agree.}\label{tab:points-SiegelZeros}
\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.95}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}Xl@{}}
\toprule
point & finding \\
\midrule
quantifier order: the constant c precedes q, chi and beta, so c is absolute & MATCH \\
hypotheses: primitive, nonprincipal, real, q >= 3, beta in (0,1); none added, none missing & MATCH \\
conclusion: c <= (1 - beta) log q, non-strict as in (1.1) & MATCH \\
Mathlib meaning: IsPrimitive is conductor = level, and conductor is the least level through which chi factors & MATCH \\
Mathlib meaning: (chi a).im = 0 for all a means real-valued; values are 0 or roots of unity, so 0 or +-1 & MATCH \\
Mathlib meaning: DirichletCharacter.LFunction is ZMod.LFunction, the continuation; it equals the Dirichlet series for Re s > 1 and is entire for chi != 1 & MATCH \\
edge cases: q = 4 (odd) and q = 8 (one even, one odd) are covered & MATCH \\
edge cases: no hypothesis mentions parity, so both parities are included & MATCH \\
edge cases: nothing excludes non-prime or even conductors & MATCH \\
\bottomrule
\end{tabularx}
\end{table}

\section{Two formal routes}\label{sec:gap}

Comparator checks two theorems for the SiegelZeros challenge: exists\_absolute\_real\_zero\_gap and dirichletRealZeroBound\_proof.
Their statements are not the same Lean proposition: the first takes 0 < beta, beta < 1 and the vanishing of the L-function as three successive implications, the second as one conjunction.
ChallengeEquivalence.statements\_equivalent, in a Mathlib-only file, proves the two statements equivalent, with the axioms [propext, Classical.choice, Quot.sound].
OAI's catalogue lean/formalization.yaml names exists\_absolute\_real\_zero\_gap as the main result for the SiegelZeros config; neither it nor lean/docs/003.md names the paper's Theorem 1.
OAI proves the two theorems by two routes, the main route and the second route below.

\subsection{The main route}

Listing~\ref{lst:main-route} quotes the proof of exists\_absolute\_real\_zero\_gap and the theorem it applies.
uniform\_exclusion\_of\_local\_isolated\_bezout applies uniform\_exclusion\_of\_actual\_cutoff and obtains its spanning hypothesis from W28.actualCutoffSpanning\_of\_localBezout.
uniform\_exclusion\_of\_actual\_cutoff argues by contradiction: it takes W63.exists\_good\_mass\_for\_actual\_zeros\_normalized, fixes H := 86713344, takes a contrary sequence of genuine zeros, and closes with false\_of\_eventual\_exists\_pivot\_master and exists\_actual\_character\_pivot\_master.

\begin{listing}[tbp]
\caption{The main route: OAI/\allowbreak NumberTheory/\allowbreak SiegelZeros/\allowbreak Conclusions/\allowbreak Theorem.lean:18-19 and Intersection/BezoutBoundary.lean:13-19 (openai/math fd4aeeb).}\label{lst:main-route}
\begin{Verbatim}
  exact SiegelZerosAwei.W50.uniform_exclusion_of_local_isolated_bezout
    (W22.localIsolatedBezout_of_actual_regular_selection ℂ)
\end{Verbatim}
\begin{Verbatim}
theorem uniform_exclusion_of_local_isolated_bezout
    (hBezout : W22.LocalIsolatedBezoutStatement ℂ) :
    UniformSiegelZeroExclusion := by
  apply uniform_exclusion_of_actual_cutoff
  intro H N hH hHN _hN d a hd hd1 hd2 ha
  exact W28.actualCutoffSpanning_of_localBezout hBezout H N (by omega) hHN
    d hd hd1 hd2 a ha
\end{Verbatim}
\end{listing}

The spanning hypothesis is W50.ActualCutoffSpanning (Listing~\ref{lst:cutoff-spanning}).
It states that, over L = rootField a sqrtTwo, the weighted theta rows of the box exponents span when restricted to the weighted cutoff W62.cutoff H (sourceCutoff H N).
The cutoff is the set of indices with a.coords 0 + H a.coords 1 + H a.coords 2 at most sourceCutoff H N, the floor of 96 H\textasciicircum(2/3) N\textasciicircum(4/3).
actualCutoffSpanning\_of\_localBezout proves it for 0 < H <= N and squarefree d != 1, 2 from W22.LocalIsolatedBezoutStatement C, by mapping to C with rowSpan\_top\_of\_field\_map and applying actual\_complex\_cutoff\_spanning.
That theorem combines cutoff\_span\_of\_rectangularAssertion with actual\_rectangularAssertion\_of\_localBezout.
RectangularAssertion (Listing~\ref{lst:rect-assertion}) is a zero test with Corollary 4's bounds, 32 H\textasciicircum(2/3) N\textasciicircum(4/3) and 32 H\textasciicircum(-1/3) N\textasciicircum(4/3).
So the main route does not use actual\_biquadratic\_rectangle\_span, but it proves a zero test with the same constants as Corollary 4, from the local Bezout statement.

\begin{listing}[tbp]
\caption{The main route's spanning statement, OAI/\allowbreak NumberTheory/\allowbreak SiegelZeros/\allowbreak Structure/\allowbreak ArithmeticCutoffTransport.lean:356-366 (openai/math fd4aeeb).}\label{lst:cutoff-spanning}
\begin{Verbatim}
def ActualCutoffSpanning (H N : ℕ) (d : ℤ) (a : ℂ) (ha : a ^ 2 = (d : ℂ)) : Prop :=
  let L := SiegelZeros.W10.rootField a W60.sqrtTwo
  let f := algebraMap (𝓞 L) L
  let u := W37.integralRootA a W60.sqrtTwo d ha W60.sqrtTwo_sq
  let v := W37.integralRootB a W60.sqrtTwo d ha W60.sqrtTwo_sq
  let n : Fin (N ^ 4) → Fin 4 → ℤ := fun j i => (boxExponents N j i : ℤ)
  W29.rowSpan (K := L)
    (W60.weightedRow f (fun j => Awei.W39.theta u v (n j))
      (fun j => Awei.W39.theta (-u) v (n j))
      (fun j => Awei.W39.theta (-u) (-v) (n j)))
    (W62.cutoff H (sourceCutoff H N)) = ⊤
\end{Verbatim}
\end{listing}

\begin{listing}[tbp]
\caption{The zero test on the main route, OAI/\allowbreak NumberTheory/\allowbreak SiegelZeros/\allowbreak Determinants/\allowbreak RectangleDeterminant.lean:31-37 (openai/math fd4aeeb).}\label{lst:rect-assertion}
\begin{Verbatim}
def RectangularAssertion (v : Fin 3 → Fin 4 → K) (H N : ℕ) : Prop :=
  ∀ p : MvPolynomial (Fin 4) K, InBox N p →
    (∀ a : Fin 3 → ℕ,
      (a 0 : ℝ) ≤ 32 * (H : ℝ) ^ (2 / 3 : ℝ) * (N : ℝ) ^ (4 / 3 : ℝ) →
      (a 1 : ℝ) ≤ 32 * (H : ℝ) ^ (-(1 / 3 : ℝ)) * (N : ℝ) ^ (4 / 3 : ℝ) →
      (a 2 : ℝ) ≤ 32 * (H : ℝ) ^ (-(1 / 3 : ℝ)) * (N : ℝ) ^ (4 / 3 : ℝ) →
      MvPolynomial.eval (fun _ => (1 : K)) (mixedInvariant v a p) = 0) → p = 0
\end{Verbatim}
\end{listing}

At fd4aeeb the closure of exists\_absolute\_real\_zero\_gap has 107760 constants.
It contains no constant from the 7/8 development, and neither dirichletRealZeroBound\_proof nor actual\_biquadratic\_rectangle\_span.
It contains 9434 CategoryTheory and 3024 AlgebraicGeometry names.

\subsection{The second route}

dirichletRealZeroBound\_proof is exact WeightedTorusJets.dirichlet\_real\_zero\_bound, proved from source\_real\_zero\_uniform\_master\_bound.
This route reaches the paper's Corollary 4 as the theorem actual\_biquadratic\_rectangle\_span, stated at OAI/NumberTheory/SiegelZeros/Structure/InvariantJetLinearMap.lean:471-484.
The file is identical at adc7f12 and fd4aeeb, with LF sha256 \hash{09b8bd7fa82365e69caebfad466d039d85084595376766a731945fa5c11a2bdc}.
Listing~\ref{lst:oai-cor4} quotes the statement.

\begin{listing}[tbp]
\caption{OAI's Corollary 4, OAI/\allowbreak NumberTheory/\allowbreak SiegelZeros/\allowbreak Structure/\allowbreak InvariantJetLinearMap.lean:471-484 (LF sha256 09b8bd7f\ldots, identical at adc7f12 and fd4aeeb).}\label{lst:oai-cor4}
\begin{Verbatim}
theorem actual_biquadratic_rectangle_span
    {K κ : Type*} [Field K] [NumberField K] [Fintype κ]
    (a b : K) (v : Module.Basis (Fin 4) ℚ K)
    (hv : ∀ i, v i = ![1, a, b, a * b] i) (σ τ : K ≃ₐ[ℚ] K)
    (hσa : σ a = -a) (hσb : σ b = b) (hτa : τ a = a) (hτb : τ b = -b)
    (H N : ℕ) (hH : 0 < H) (hHN : H ≤ N)
    (n : κ → Fin 4 → ℕ) (hninj : Function.Injective n) (hn : ∀ j i, n j i < N) :
    let θ := fun j => ∑ i : Fin 4, (n j i : K) * ![1, a, b, a * b] i
    Submodule.span K
      ((fun α : Fin 3 → ℕ => fun j => θ j ^ α 0 * σ (θ j) ^ α 1 *
        (σ * τ) (θ j) ^ α 2) '' {α : Fin 3 → ℕ |
          (α 0 : ℝ) ≤ 32 * (H : ℝ) ^ (2 / 3 : ℝ) * (N : ℝ) ^ (4 / 3 : ℝ) ∧
          (α 1 : ℝ) ≤ 32 * (H : ℝ) ^ (-(1 / 3 : ℝ)) * (N : ℝ) ^ (4 / 3 : ℝ) ∧
          (α 2 : ℝ) ≤ 32 * (H : ℝ) ^ (-(1 / 3 : ℝ)) * (N : ℝ) ^ (4 / 3 : ℝ)}) = ⊤ := by
\end{Verbatim}
\end{listing}

Inside its proof, line 493 applies Geometry.source\_rectangle\_span\_of\_polynomial\_zero\_test and line 496 applies Geometry.uniform\_rectangular\_multiplicity; a text search of lines 485-511 finds no other line naming either lemma.
So on this route OAI proves Corollary 4 by a multiplicity estimate, uniform\_rectangular\_multiplicity, and not by the paper's argument for Lemma 3.
Within the SiegelZeros tree, actual\_biquadratic\_rectangle\_span is used only at CharacterGlobalGreedyDeterminantMasterBounds.lean:138, by a text search of all OAI .lean sources.
After line 138 is replaced, the closure of dirichletRealZeroBound\_proof no longer contains actual\_biquadratic\_rectangle\_span, so line 138 was its only use in that closure.
The control scan of dirichletRealZeroBound\_proof finds 116314 constants in its closure, among them actual\_biquadratic\_rectangle\_span, uniform\_rectangular\_multiplicity and source\_rectangle\_span\_of\_polynomial\_zero\_test, at adc7f12 and again at fd4aeeb.
exists\_good\_mass\_for\_actual\_zeros\_normalized, false\_of\_eventual\_exists\_pivot\_master and exists\_actual\_character\_pivot\_master are in the closure of exists\_absolute\_real\_zero\_gap and in neither the control nor the rerouted closure of dirichletRealZeroBound\_proof.

Three further configurations load modules from a separate copy of this code (namespace OAI.Erdos970), with its own multiplicity estimate.
The reroute concerns the SiegelZeros chain only.
The three are Jacobsthal, JacobsthalImproved and OstmannPrimes, each with a module under OAI.NumberTheory.Jacobsthal.Siegel in its solution import closure (3 of 416 configs); this is an import closure, not a declaration closure.

Rerouting removes 9936 (6901 + 3035) names in the CategoryTheory and AlgebraicGeometry namespaces from route 2, the closure of dirichletRealZeroBound\_proof, counting the names reachable from the root through types and values, as \#find\_deps does.
Counted by first name component in the closures, dirichletRealZeroBound\_proof has 9454 and 3035 such names in the control and 2553 and 0 in the reroute; the difference, 6901 and 3035, equals that figure.
\footnote{Counted over the full lean4export dumps, every declaration in the dump including unreferenced recursors and constructors, the removal is 10107 (7048 + 3059).
}

\subsection{The three spanning statements compared}

Table~\ref{tab:spanning} compares the main route's spanning statement with Lemma3.rectangle and with OAI's actual\_biquadratic\_rectangle\_span, by reading the statements (INFERRED).
By that reading, Lemma3.rectangle, applied with A the directions matrix and c = omegaCoefficients, plus the inclusion of the rectangle in the weighted cutoff and OAI's own rowSpan\_top\_of\_field\_map and boxEnumeration reindexing, would plausibly give ActualCutoffSpanning without the local Bezout statement.
No such proof was written or run.

\begin{table}[tbp]
\caption{The spanning statements, by reading the source (INFERRED).}\label{tab:spanning}
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
aspect & comparison \\
\midrule
rows & all three use products of the three conjugate linear forms of n with exponents a 0, a 1, a 2; after mapping to C the main route's rows are those of A = the directions matrix, whose kernel is spanned by omegaCoefficients \\
exponents & Lemma3.rectangle and actual\_biquadratic\_rectangle\_span: the rectangle a 0 <= 32 H\textasciicircum(2/3) N\textasciicircum(4/3), a 1, a 2 <= 32 H\textasciicircum(-1/3) N\textasciicircum(4/3); the main route: the weighted cutoff a 0 + H a 1 + H a 2 <= floor(96 H\textasciicircum(2/3) N\textasciicircum(4/3)), which contains that rectangle \\
field & Lemma3.rectangle: C; actual\_biquadratic\_rectangle\_span: the number field K; the main route: L = rootField a sqrtTwo, reached from C by rowSpan\_top\_of\_field\_map \\
differences & index set (rectangle versus weighted cutoff), form (span versus the zero test RectangularAssertion), field (C versus L), indexing (Index H, Fin (N\textasciicircum4)) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Lemma 3 and Corollary 4}\label{sec:lemma3}

We proved the paper's Lemma 3 and Corollary 4 in Lean, following the paper's argument, and bridged Corollary 4 to OAI's statement of it.

\subsection{Statements}

Lemma3.interpolation, the paper's Lemma 3, is stated at lean-checks/Lemma3.lean:816-825, and that file imports Mathlib only.
The comparator copy lean-checks/comparator-copy/PaperLemma3/Lemma3.lean equals lean-checks/Lemma3.lean through ``end Lemma3'' and has sha256 \hash{1ce196f54fa98689bbea6bd74f2abdb110f5cbcca2eecddcca9316b8af465283}.
It is the file installed for the accepted rerouted Comparator run.
Listing~\ref{lst:interpolation} quotes the statement from the comparator copy, and Listing~\ref{lst:pt} quotes the definition of Pt.
The paper states its Lemma 3 at refs/siegel-paper.tex:252-267.
Its lines 253-266 read:
\begin{paperquote}{3.1}
Let $A:\C^4\to\C^3$ be a surjective linear map, with $\ker A=\C c$, where the
four coordinates of $c$ are linearly independent over $\Q$.
Let $N\ge1$ and $t_1,t_2,t_3$ be integers satisfying
\begin{equation}\label{eq:budget}
 t_j\ge3(N-1)\quad(1\le j\le3),\qquad
 \prod_{j=1}^3\bigl(t_j-3(N-1)+1\bigr)>(4N-3)^4.
\end{equation}
Set $E_N=\{0,\ldots,N-1\}^4$ and
\[
 \cP_t=\{B\in\C[z_1,z_2,z_3]:\deg_{z_j}B\le t_j
                                      \text{ for }1\le j\le3\}.
\]
Then the evaluation map $B\mapsto(B(An))_{n\in E_N}$ from
$\cP_t$ to $\C^{E_N}$ is surjective.
\end{paperquote}
By reading the Lean statement against the paper's text, Lemma3.interpolation matches the paper's Lemma 3, tex 252-267, clause by clause (Read by J. Reilly, 2026-10-27: MATCH).

\begin{listing}[tbp]
\caption{Lemma 3, lean-checks/\allowbreak comparator-copy/\allowbreak PaperLemma3/\allowbreak Lemma3.lean:817-826 (sha256 1ce196f5\ldots).}\label{lst:interpolation}
\begin{Verbatim}
theorem interpolation
    (A : (Fin 4 → ℂ) →ₗ[ℂ] (Fin 3 → ℂ)) (hA : Function.Surjective A)
    (c : Fin 4 → ℂ) (hker : LinearMap.ker A = Submodule.span ℂ {c})
    (hc : LinearIndependent ℚ c)
    (N : ℕ) (hN : 1 ≤ N) (t : Fin 3 → ℤ)
    (ht : ∀ j, 3 * ((N : ℤ) - 1) ≤ t j)
    (hbudget : (4 * (N : ℤ) - 3) ^ 4 < ∏ j, (t j - 3 * ((N : ℤ) - 1) + 1)) :
    Function.Surjective
      (fun B : Pt t => fun n : Fin 4 → Fin N =>
        eval (A (fun i => ((n i : ℕ) : ℂ))) (B : MvPolynomial (Fin 3) ℂ)) := by
\end{Verbatim}
\end{listing}

\begin{listing}[tbp]
\caption{The box Pt, lean-checks/Lemma3.lean:42-43.}\label{lst:pt}
\begin{Verbatim}
def Pt (t : Fin 3 → ℤ) : Set (MvPolynomial (Fin 3) ℂ) :=
  {B | ∀ j, (B.degreeOf j : ℤ) ≤ t j}
\end{Verbatim}
\end{listing}

Lemma3.rectangle, the paper's Corollary 4, is stated in the comparator copy Bridge.lean, installed for the accepted rerouted run (sha256 \hash{af401514808dde5bb913ce8e87cc5280b704a234ea324897d1a1ced1f218f250}).
Listing~\ref{lst:rectangle} quotes it.
The paper states its Corollary 4 at refs/siegel-paper.tex:410-420.
Its lines 411-419 read:
\begin{paperquote}{}
\expandafter\def\csname paperref@lem:interpolation\endcsname{3}\renewcommand{\ref}[1]{\csname paperref@#1\endcsname}
Let $A$ satisfy the hypotheses of Lemma~\ref{lem:interpolation}.
For integers $1\le H\le N$, set
\[
 U=N^{4/3},\qquad T_1=32H^{2/3}U,
 \qquad T_2=T_3=32H^{-1/3}U.
\]
The rows $((An)_1^{\alpha_1}(An)_2^{\alpha_2}(An)_3^{\alpha_3})_{n\in E_N}$,
with $\alpha\in\N^3$ and $\alpha_j\le T_j$, span $\C^{E_N}$.
The constant $32$ is independent of $A$ and $H$.
\end{paperquote}
By reading the Lean statement against the paper's text, Lemma3.rectangle matches the paper's Corollary 4, tex 410-420 (Read by J. Reilly, 2026-10-27: MATCH).
The copies of interpolation, rectangle, bridge\_main, bridge\_descent and via\_lemma3 in the comparator copy and in lean-checks/Lemma3Bridged.lean are identical.

\begin{listing}[tbp]
\caption{Corollary 4, lean-checks/\allowbreak comparator-copy/\allowbreak PaperLemma3/\allowbreak Bridge.lean:96-109 (sha256 af401514\ldots).}\label{lst:rectangle}
\begin{Verbatim}
/-- **Corollary 4** (`cor:rectangle`, tex lines 410–420). -/
theorem rectangle
    (A : (Fin 4 → ℂ) →ₗ[ℂ] (Fin 3 → ℂ)) (hA : Function.Surjective A)
    (c : Fin 4 → ℂ) (hker : LinearMap.ker A = Submodule.span ℂ {c})
    (hc : LinearIndependent ℚ c)
    (H N : ℕ) (hH : 1 ≤ H) (hHN : H ≤ N) :
    Submodule.span ℂ
      ((fun α : Fin 3 → ℕ => fun n : Fin 4 → Fin N =>
          A (fun i => ((n i : ℕ) : ℂ)) 0 ^ α 0 * A (fun i => ((n i : ℕ) : ℂ)) 1 ^ α 1 *
            A (fun i => ((n i : ℕ) : ℂ)) 2 ^ α 2) ''
        {α : Fin 3 → ℕ |
          (α 0 : ℝ) ≤ 32 * (H : ℝ) ^ (2 / 3 : ℝ) * (N : ℝ) ^ (4 / 3 : ℝ) ∧
          (α 1 : ℝ) ≤ 32 * (H : ℝ) ^ (-(1 / 3 : ℝ)) * (N : ℝ) ^ (4 / 3 : ℝ) ∧
          (α 2 : ℝ) ≤ 32 * (H : ℝ) ^ (-(1 / 3 : ℝ)) * (N : ℝ) ^ (4 / 3 : ℝ)}) = ⊤ := by
\end{Verbatim}
\end{listing}

\subsection{Structure of the proof}

Table~\ref{tab:lemma3-structure} lists the sub-lemmas of the Lean proof of Lemma 3 with their line ranges in the comparator copy, grouped under the paper's proof steps (tex 268-408).
The main proof Lemma3.interpolation (816-985) calls each group in order at its ``-- Step'' comments.
Opening the proof, exists\_annihilator and p5\_PtSub give the weights of eq:moments, which is not one of the six named steps.
Six helpers are used across several steps and are not placed in one group: zR 29-30, zC 32-33, emb 35-36, sqd 38-39, Pt 41-43, p5\_eval\_aeval 614-620.

\begin{table}[tbp]
\caption{The Lean proof of Lemma 3 in lean-checks/\allowbreak comparator-copy/\allowbreak PaperLemma3/\allowbreak Lemma3.lean, by the paper's proof steps. Line ranges run from docstring to last line.}\label{tab:lemma3-structure}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}X l@{}}
\toprule
step & sub-lemmas & main proof \\
\midrule
opening, eq:moments (not one of the six steps) & exists\_annihilator 624-661, p5\_PtSub 591-612 & 829-845 \\
dimension count, zeros of R (eq:zeros) & four\_hull\_subset\_cube 663-681, exists\_vanishing 683-738 & 846-885 \\
supporting face and nearest point & exists\_lattice\_nonvanishing 740-770, exists\_nearest 87-148, p1\_var\_ineq 57-85, p1\_coord\_le\_sqd 51-55, p1\_dot\_self\_nonneg 47-49, quarter\_mem\_face 150-208 & 886-909 \\
vertex choice (eq:vertex) & exists\_heavy\_vertex 224-299 & 910-916 \\
off-face vanishing (eq:distance, eq:offface) & closer\_point 301-340, p2\_dot\_expand 213-218, p2\_dot\_self\_nonneg 220-222 & 917-939 \\
Lagrange polynomial Q & exists\_int\_hyperplane 371-432, p3\_g 342-352, p3\_g\_apply 354-354, p3\_clear 356-369, int\_comb\_ne\_zero 434-443, exists\_lagrange 471-586, p4\_linP 445-448, p4\_eval\_linP 450-455, p4\_deg\_linP 457-461, p4\_rL 463-465, p4\_rL\_apply 467-469 & 940-947 \\
final contradiction (B = Q R(z + A(m - u))) & exists\_translate 772-812 & 948-985 \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{The bridge to OAI's Corollary 4}

Lemma3.actual\_biquadratic\_rectangle\_span\_via\_lemma3 is stated in Bridge.lean, and by type\_of\% it has exactly the type of OAI's theorem (Listing~\ref{lst:via}).
The embedding K -> C is chosen as IsAlgClosed.lift, not taken as a hypothesis (Bridge.lean:214).
The kernel vector is OAI's biquadraticCoefficients, defined as \texttt{![1, a⁻¹, -b⁻¹, -(a * b)⁻¹]} at InvariantJetLinearMap.lean:321-322.
ker A = span \{c\} is proved inline in bridge\_main (Bridge.lean:231-254), which is stated at Bridge.lean:196-211.
bridge\_descent (Bridge.lean:147-155) does both the descent from C to K and the restriction to an injective family.
In Mathlib d13f23b, AlgEquiv.mul\_apply gives (e₁ * e₂) x = e₁ (e₂ x), so the third row of A is phi(sigma(tau(1, a, b, ab))).
Listing~\ref{lst:mulapply} quotes its source line, Mathlib/Algebra/Algebra/Equiv.lean:663.
The bridge reuses two OAI setup lemmas: source\_same\_witness\_hyperplane (InvariantJetLinearMap.lean:447-455) and biquadraticCoefficients\_linearIndependent (InvariantJetLinearMap.lean:380-397, with its \_map form at 424-430).

\begin{listing}[tbp]
\caption{The bridge theorem, lean-checks/\allowbreak comparator-copy/\allowbreak PaperLemma3/\allowbreak Bridge.lean:288-290.}\label{lst:via}
\begin{Verbatim}
/-- OAI's Corollary 4, proved via the paper's Lemma 3 instead of the multiplicity estimate. -/
theorem actual_biquadratic_rectangle_span_via_lemma3 :
    type_of% @OAI.SiegelZeros.WeightedTorusJets.actual_biquadratic_rectangle_span := by
\end{Verbatim}
\end{listing}

\begin{listing}[tbp]
\caption{AlgEquiv.mul\_apply, Mathlib d13f23b Mathlib/\allowbreak Algebra/\allowbreak Algebra/\allowbreak Equiv.lean:663, as copied in results/2026-10-26-claims-ledger/mathlib-algequiv-mul\_apply.txt.}\label{lst:mulapply}
\begin{Verbatim}
theorem mul_apply (e₁ e₂ : A₁ ≃ₐ[R] A₁) (x : A₁) : (e₁ * e₂) x = e₁ (e₂ x) :=
\end{Verbatim}
\end{listing}

\subsection{Checks}

All nine declarations compiled from the comparator copy itself (PaperLemma3/Lemma3.lean and Bridge.lean) depend on the axioms [propext, Classical.choice, Quot.sound], at fd4aeeb under the 45-family deny list.
The same axioms were recorded for interpolation, rectangle and via\_lemma3 in Lemma3Bridged.lean at adc7f12 on 2026-10-08.
\footnote{A fresh run on 2026-10-26 at 21:43, of Lemma3Bridged.lean at fd4aeeb under the 45-family deny list, gave the same three axioms lines.
}
A standalone check of the export of via\_lemma3 by nanoda 3a24072 accepted it, with 61810 declarations checked.
The same export with Classical.choice not permitted was rejected (exit 1).
The export with rectangle's proof replaced by interpolation's proof was rejected (exit 101).
These nanoda runs ran as checker via sudo -u checker, with no systemd-run unit and no address-family filter.

An exact execution of the proof of Lemma 3 in Python Fraction arithmetic (src/lemma3\_construct.py) ran 540 instances at N = 2, 3, with 28 checks each, and all pass.
This covers the proof steps at N = 2, 3 only, not the lemma in general.
\footnote{Two working drafts in lean-checks/ are not cited: Lemma3\_Cor4.lean proves interpolation by sorry (line 31), so its rectangle depends on sorryAx, and Lemma3\_Bridge.lean proves rectangle by sorry (line 20).
The canonical Bridge.lean imports neither.
}

\section{The reroute}\label{sec:reroute}

The reroute replaces OAI's Corollary 4 in the second route, dirichletRealZeroBound\_proof, with the Lean proof of Section~\ref{sec:lemma3}.
It changes one tracked file of openai/math by +2/-1 lines, an import and the term at line 138, and adds the two modules PaperLemma3/Lemma3.lean and PaperLemma3/Bridge.lean.
The installed files have sha256 1ce196f5\ldots{} and af401514\ldots{}, and the patch is 1 file +2/-1.
The patch applies cleanly at fd4aeeb, and the patched file is byte-identical at adc7f12 and fd4aeeb.

\subsection{The runs at fd4aeeb}

The primary record is a pair of Comparator runs at openai/math fd4aeeb, in results/2026-10-27-reroute-fd4aeeb/: a control on the unmodified code and the reroute.
Both ran the official Comparator with nanoda 3a24072 enabled, under the 45-family deny list and a 16G v1 cgroup cap.
Both runs are accepted by Comparator with both kernels, with exit 0.
Table~\ref{tab:reroute} gives the verdicts, the dependency scans of dirichletRealZeroBound\_proof, and the time and memory of each run.
The rerouted closure of dirichletRealZeroBound\_proof matches only via\_lemma3 and interpolation, and none of the three OAI lemmas.
Both scan blocks are identical to the 2026-10-09 blocks at adc7f12 (counts, matches, axioms).
The reroute leaves exists\_absolute\_real\_zero\_gap unchanged: its closure has 107760 constants in both clones, with none of the three OAI lemmas.
The guard made no stops during the two runs.

\begin{table}[tbp]
\caption{The SiegelZeros control and reroute at openai/math fd4aeeb (results/2026-10-27-reroute-fd4aeeb/). Prebuild: lake build of the solution and challenge modules, 4 threads. Comparator run: nanoda 3a24072 enabled, 16G v1 cgroup cap, 45-family deny list.}\label{tab:reroute}
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
run & verdict & scan & prebuild & Comparator run \\
\midrule
control & ACCEPT\_BOTH; exit 0 & 116314 constants in closure & 11min 19.935s; 9243 jobs & 842 s; max RSS 7707508 kB; cgroup max\_usage 7412195328 B; oom\_kill 0 \\
reroute & ACCEPT\_BOTH; exit 0 & 92658 constants in closure & 1min 39.395s; 9245 jobs & 659 s; max RSS 7662352 kB; cgroup max\_usage 6280855552 B; oom\_kill 0 \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{The clone}

The runs used a local clone of fd4aeeb; package directory reused read-only from the original clone; OAI closure built from scratch.
The clone /home/checker/math-r2 is a local git clone of /home/checker/math, at fd4aeeb with 0 tracked changes, and its lake-manifest.json, lean-toolchain and lakefile.lean equal the original's.
Its lean/.lake/packages is bind-mounted read-only from the original clone, a write as checker was refused, and the mount was removed at the end.
The clone was created at 2026-10-26 22:17:36, its lean/.lake/build directory was created at 22:19:37, after the control prebuild started (22:19:09), and the oldest OAI .olean dates from 22:19:53.
The reroute prebuild ran in the same clone, after the control, with the two PaperLemma3 modules and the +2/-1 patch.
\footnote{By the order of the runs and lake's incremental build, the reroute prebuild is shorter because lake reused the control's build outputs and rebuilt only the two new modules, the patched module and the modules that depend on it (INFERRED).
The prebuild log lists only modules that printed warnings, so the set of rebuilt modules is not recorded.
}

\subsection{Corroboration at adc7f12}

The same substitution was first run at adc7f12 on 2026-10-09.
There the rerouted clone differs from openai/math in 1 tracked file, +2/-1, plus the two untracked PaperLemma3 modules.
The challenge file is unchanged, with sha256 \hash{bedaac0248a641910f79a380d9702d82c6bfbbfd3760a69d27c72c5d8fb136ce}.
The rerouted Comparator run built 9244 jobs and was accepted by Comparator with both kernels, with exit 0.
Its dependency scan of dirichletRealZeroBound\_proof finds 92658 constants in the closure, matching only via\_lemma3 and interpolation, against 116314 in the control.
After line 138 is replaced, the closure no longer contains actual\_biquadratic\_rectangle\_span.

The rerouted chain still imports the patched PrimeNumberTheoremAnd.SiegelZeros.HadamardSupport.

\section{Corpus context}\label{sec:corpus}

We replayed the Comparator configs of openai/math, the 189 referenced by formalization.yaml and the 227 unreferenced ones, with the official tool set, nanoda 3a24072.
Of the 189 configs referenced by formalization.yaml, 187 were replayed at fd4aeeb and 2 (SiegelZeros, QuasiRiemannHypothesis) in the pilot at adc7f12.
At fd4aeeb, both kernels accept 178 of the 187, and 9 are ACCEPT\_LEAN\_ONLY because nanoda 3a24072 crashes.
The extended replay of the 227 unreferenced configs gives 212 results, with 15 not checked here.
Table~\ref{tab:corpus} gives the outcomes, with the official tool set and the unofficial nanoda builds in separate columns.

\begin{table}[tbp]
\caption{Corpus outcomes. Official: Comparator with nanoda 3a24072. Unofficial: other nanoda builds, reported separately. Independent replay: results STATED by nealmcb at 1ca7ff2 \cite{mcburnett-tooling}.}\label{tab:corpus}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
configs & official & unofficial & independent replay \\
\midrule
189 referenced & 187 + 2; 178 / 9 (both kernels / Lean only) & 9 of 9 pass with f67473b & see the 416 row \\
227 unreferenced & 212 / 15; ACCEPT\_BOTH 205, LEAN\_ACCEPT\_NANODA\_CRASH 6, TIMEOUT 1, NOT\_CHECKED\_HERE 15 & see next rows & see the 416 row \\
Catalan, KMedianThreshold & NOT\_CHECKED\_HERE; Lean-kernel Comparator runs here: 369 s; exit 0 (KMedianThreshold), 2234 s; exit 0 (Catalan) & both kernels (unofficial nanoda) & 10 \\
Continuum\-Coulomb\-Hardness & not completed on this machine (memory) & none & mixed; see footnote \\
all 416 & outcome comparison: 416 compared; 402 agree; 0 disagree; 14 no verdict here & & 416/416 (Comparator as shipped); 401/416 (nanoda 3a24072 at 1 GiB stack) \cite{nanoda-issue-55} \\
export sizes & 146 (0 differ, 14 not comparable); 11 (13 incl. 2 from extended records) & & \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Agreement with an independent replay}

Neal McBurnett's repository \cite{mcburnett-tooling} states that Comparator, as shipped, accepts all 416 configs at fd4aeeb.
Against all our recorded results, 416 configs were compared, 402 agree, 0 disagree, and 14 have no verdict here; none lacks a verdict there.
So every config with a verdict on both sides agrees: 402 of 402.
Our SiegelZeros record in this comparison is the fd4aeeb control run, and QuasiRiemannHypothesis is the adc7f12 pilot, whose config, challenge and solution import closure are byte-identical at fd4aeeb.
Export sizes equal his for 146 extended-replay exports, with 0 differing and 14 not comparable, and to the byte for the 11 configs of the 2026-10-26 nanoda matrix.
\footnote{The 14 configs with no verdict here are ContinuumCoulombHardness, CycleCliqueRamsey, DefocusingNLS, FalconerAllDimensions, InvariantIsing, JointDickman, MUBSix, OrdinaryTwoPointCorrelations, OstmannComplete, PattersonFirstMoment, PolycyclicRecognition, SurfaceImmersion, UniversalTensorSquares (NOT\_CHECKED\_HERE) and PlanarPacking (TIMEOUT).
}

\subsection{ContinuumCoulombHardness}

ContinuumCoulombHardness could not be built here: the guard stopped the build at 4 and at 2 threads, and it is permanently deferred.
\footnote{All four records are nealmcb's at 1ca7ff2 (STATED) \cite{mcburnett-tooling}. His Comparator as shipped accepts it, at 923.63 s.
His kernel-pair sweep records lean\_rc 1 (454.4 s) and nanoda\_rc 1 (99.3 s) on his export.
His nanoda retests give f67473b: 0 / 130.1 s / 24.23 GiB; 0 / 114.3 s / 24.26 GiB; 134 / 28.6 s; 134 / 28.8 s; and 998e0a8: 134 / 32.8 s.
With the let fix and the Nat.succ guard at STACK\_SIZE 64 MiB, nanoda 37cb87b passes it at 50.0 s and 1.8GB; with the let fix alone it overflows at 64 MiB (34 s, 4GB) and 256 MiB (48 s, 13GB).
}

\subsection{nanoda failures}

By interpreting the per-config outcomes across nanoda builds, the nanoda failures fall into three classes (INFERRED).
Class 1 is the RoundTables group (8), the Laughlin group (3), KMedianThreshold and Catalan.
Class 2 is KaplanskyFinitelyPresented, GroupRingDeterminant and KaplanskyDirectFiniteness (COMPUTED), with MatchingFPRAS, ContingencyTables, LogspaceEquality, RandomizedMeanPayoff and PeriodicGroup (STATED).
Class 3 is SquareDifference \cite{nanoda-issue-62}.
nealmcb states that on nanoda master ten openai/math configs fail, and that with the let fix, the Nat.succ guard and STACK\_SIZE 64 MiB all ten check \cite{nanoda-issue-61}.
\footnote{The patch used for the unofficial build B3 is nealmcb's nanoda-let-fvar-and-succ-guard-37cb87b.patch, sha256 \hash{edd9824f5fd93c86d3f52acea1373a915ccfddf23db33c5e919f03f7c642bc30}.
His 416-config sweep ran on nanoda master 8199c74.
}

\section{Threats to validity}\label{sec:threats}

\paragraph{Kernel trust.}
Comparator's README states its guarantees under six assumptions, among them that ``The Lean kernel is correct (with `external\_kernels` this can be reduced to "At least one of the Lean kernel or the `external\_kernels` is correct")''.
By Comparator's and lean4export's READMEs, both kernel checks depend on the same Lake build and the same lean4export export, while only the Lean kernel's check runs inside the Comparator process.
Two kernels therefore reduce the risk of a kernel bug but not of an exporter or build bug.

\paragraph{What agreement does not test.}
Our replay agrees with an independent replay on all 402 configurations where both have a verdict.
Every outcome on both sides of that comparison was acceptance, so the comparison does not test rejection.
Rejection is tested by negative controls.
The standalone nanoda check rejects the Lemma 3 export with Classical.choice not permitted (exit 1), and rejects it with rectangle's proof replaced by interpolation's proof (exit 101).
Comparator rejects the SiegelZeros solution with Classical.choice not permitted (Illegal axiom detected, exit 1) and with the challenge statement altered (statement mismatch, exit 1).

\paragraph{Statement faithfulness is by reading.}
The six statement matches rest on reading, signed off by the author, and the reasoning behind them is recorded point by point, also signed off.
The non-vacuity lemmas rule out a vacuous challenge but do not establish faithfulness.
The HeckeSevenEighths match rests partly on Lean lemmas (the lattice series for Re s > 1 and holomorphy off {0, 1}) and partly on reading; the six-generator identification itself is not formalized in Lean.

\paragraph{Scope of the reroute.}
The reroute changes one of the two checked theorems, dirichletRealZeroBound\_proof.
``Only use'' of actual\_biquadratic\_rectangle\_span holds within the SiegelZeros tree.
The separate copy in namespace OAI.Erdos970 is measured at import level only, for 3 of 416 configurations.
The dependency scan matches five names (uniform\_rectangular\_multiplicity, source\_rectangle\_span\_of\_polynomial\_zero\_test, actual\_biquadratic\_rectangle\_span, actual\_biquadratic\_rectangle\_span\_via\_lemma3, interpolation), so ``no longer contains'' applies to those names only.

\paragraph{Dependencies.}
The rerouted chain still imports OpenAI's patched PrimeNumberTheoremAnd.SiegelZeros.HadamardSupport, whose correctness is outside this work.

\paragraph{Sandbox.}
The primary results ran under a deny list naming all 45 address families of kernel 5.15.167.4, under which all 138 socket() calls of an all-families probe fail.
Earlier runs used a 5-family filter, which denied IP, Unix-domain, netlink and packet sockets but left AF\_VSOCK open, with a connection to the Windows host succeeding, and also left AF\_PPPOX and AF\_ALG creatable \cite{grwtsk-40}.
Three runs had no network filter: the NonVacuity lemmas, the standalone nanoda run and the statement-check build.
None of those three is a run where a filter affects the result.

\paragraph{Platform.}
The WSL memory changed from the 15,965 MB default to 24 GB at 2026-10-21 13:56:21 and to 20 GB at 2026-10-22 08:10, during the extended replay.
MemoryMax is not enforced in this WSL; a 600 MB allocation under MemoryMax=200M runs to the end, so each capped run set its own v1 memory cgroup instead.
For the fd4aeeb runs the package directory was bind-mounted read-only from the original clone, and the OAI closure was built from scratch.

\paragraph{Superseded method.}
lean-checks/MainRerouted.lean defines a metaprogram, elab "\#reroute", which adds copies of the closure with addDecl; it is not evidence for any claim here, and its results file is not cited.

\paragraph{Tool versions.}
The official nanoda pin is 3a24072; the results from f67473b, 37cb87b and 37cb87b with nealmcb's patch are unofficial and are reported separately.

\section{Artifacts}\label{sec:artifacts}

The repository state of this final version is tagged paper-v1.

\paragraph{Archived packets.}
Zenodo record 10.5281/zenodo.23269528 holds the reviewer packet v1 zip, from the GitHub tag reviewer-packet-v1 \cite{zenodo-23269528}.
Zenodo record 10.5281/zenodo.23499651 holds the reviewer packet v2 preliminary zip, from the tag reviewer-packet-v2-preliminary \cite{zenodo-23499651}.
Zenodo record 10.5281/zenodo.23523697 holds the reviewer packet v3 zip, from the tag reviewer-packet-v3 \cite{zenodo-23523697}.
Zenodo record 10.5281/zenodo.23505836 holds the corpus replay zip, from repository commit 60552ee \cite{zenodo-23505836}.
The concept DOI of the reviewer packets is 10.5281/zenodo.23269527 \cite{zenodo-23269527}.

\paragraph{Lean files.}
lean-checks/Lemma3.lean states Lemma3.interpolation at lines 816-825 and imports Mathlib only; its LF sha256 is \hash{ecdbf400b24f9241cd03cf383bdcd97ed71e4812578e66d7159a846447f7b1a7}.
The comparator copy lean-checks/comparator-copy/PaperLemma3/Lemma3.lean, the file installed for the accepted rerouted Comparator run, has sha256 \hash{1ce196f54fa98689bbea6bd74f2abdb110f5cbcca2eecddcca9316b8af465283}.
The comparator copy lean-checks/comparator-copy/PaperLemma3/Bridge.lean states Lemma3.rectangle, Lemma3.bridge\_descent, Lemma3.bridge\_main and Lemma3.actual\_biquadratic\_rectangle\_span\_via\_lemma3, with LF sha256 \hash{af401514808dde5bb913ce8e87cc5280b704a234ea324897d1a1ced1f218f250}.
The canonical file lean-checks/Lemma3Bridged.lean has LF sha256 \hash{6ce38ac1ef33c8b46028205bb043718565b679175b63cc6fbf8089136554cdb4}, and its declarations are identical to those of the comparator copy.
lean-checks/NonVacuity.lean, with the non-vacuity lemmas, has LF sha256 \hash{b9fae4da5517a97da50d3fdb5356329f03f00b7ab935a448a999b2c59b24d9f9}.
lean-checks/README.md gives the role of each Lean file; it is committed at \hash{758b44f74a208791c4c59b898d1ba104122ae7d0}, with LF sha256 \hash{c954fe424f8450ebbbadef60ed1649f94cbd84c25223a30389e2480fc5cd8bf9}.

\paragraph{Tool pins.}
All runs used Lean 4.34.1 (5045d005), Mathlib d13f23b, Comparator v4.34.0 d03acab and lean4export v4.34.0 076e8e5 \cite{lean4,mathlib,comparator,lean4export}.
The full commits are \hash{d03acab154d269c06e60e4de7e4cc85deebff94b} for Comparator and \hash{076e8e57707e813375e8f9da8bf989799ace9680} for lean4export.
The official nanoda is 3a24072; f67473b, 37cb87b and 37cb87b with nealmcb's patch at 64 MiB are unofficial \cite{nanoda-lib}.

\paragraph{Results folders of the primary runs.}
The fd4aeeb control and reroute runs, with their dependency scans, are in results/2026-10-27-reroute-fd4aeeb/.
The axioms of the comparator copy are in results/2026-10-26-claims-ledger/axioms-comparator-copy-2026-10-26.txt.
The outcome comparison with the independent replay is in results/2026-10-27-neal-comparison/.
The equivalence of the two challenge statements and the route comparison are in results/2026-10-27-two-routes/.
The closure of exists\_absolute\_real\_zero\_gap with its defining modules is in results/2026-10-27-closure-modules/.

\section{Use of AI tools}\label{sec:ai}

Claude Code, an AI coding agent, wrote the Lean files in lean-checks/, the run scripts in wsl-comparator/ and src/, the ledger builders and check.py, and the drafts of Sections~\ref{sec:background}--\ref{sec:corpus}: every tracked file in those places has at least one commit carrying a Co-Authored-By: Claude trailer.
Claude Code also wrote the reading notes in results/2026-10-27-readings/, which record its readings before the author's.
The repository log records four public posts whose drafts were written in the Claude Code sessions.
The author states that Claude in chat did the planning and the prompts, gave the Lemma 3 and Corollary 4 statement comparison that preceded his reading, and helped draft public posts.

The author directed the work, approved each step, and performed the seven readings and the reviews of the reasoning points behind the six statement readings, each signed off in docs/log.md.
The author wrote the content of the abstract, the introduction, Section~\ref{sec:threats} and this section as point lists, and Claude Code drafted the text from them.
The author checked every reference against its source.
The author takes full responsibility for the content of this paper, including all text and code produced with AI tools.
No specialist in analytic number theory or transcendence has reviewed the mathematics.

\bibliographystyle{plainurl}
\bibliography{refs}

@misc{openai-siegel-2026,
  author       = {{OpenAI}},
  title        = {Uniform exclusion of {Landau--Siegel} zeros},
  year         = {2026},
  month        = oct,
  howpublished = {Manuscript dated October 1, 2026, openai/math, \nolinkurl{preprints/Uniform-exclusion-of-Landau-Siegel-zeros-October-1-2026/paper.pdf}, sha256 fab9f6e8\ldots, identical at commits adc7f12 and fd4aeeb},
  url          = {https://github.com/openai/math/blob/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/Uniform-exclusion-of-Landau-Siegel-zeros-October-1-2026/paper.pdf}
}

@misc{openai-qrh-2026,
  author       = {{OpenAI}},
  title        = {The Quasi-Riemann Hypothesis: A Zero-Free Half-Plane $\operatorname{Re} s>7/8$},
  year         = {2026},
  month        = sep,
  howpublished = {Manuscript dated 30 September 2026, openai/math, \nolinkurl{preprints/The-Quasi-Riemann-Hypothesis-September-30-2026/paper.pdf}, sha256 8fe93046\ldots, identical at commits adc7f12 and fd4aeeb},
  url          = {https://github.com/openai/math/blob/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026/paper.pdf}
}

@misc{openai-math-adc7f12,
  author       = {{OpenAI}},
  title        = {openai/math},
  year         = {2026},
  howpublished = {GitHub repository, commit adc7f1241b42e322a6451854ab7e4b4c146bf78a (2026-10-06)},
  url          = {https://github.com/openai/math/tree/adc7f1241b42e322a6451854ab7e4b4c146bf78a}
}

@misc{openai-math-fd4aeeb,
  author       = {{OpenAI}},
  title        = {openai/math},
  year         = {2026},
  howpublished = {GitHub repository, commit fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb (2026-10-08 UTC)},
  url          = {https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb}
}

@misc{comparator,
  author       = {{Lean FRO}},
  title        = {Comparator},
  year         = {2026},
  howpublished = {GitHub repository leanprover/comparator, tag v4.34.0, commit d03acab154d269c06e60e4de7e4cc85deebff94b (2026-09-14)},
  url          = {https://github.com/leanprover/comparator/tree/d03acab154d269c06e60e4de7e4cc85deebff94b}
}

@misc{lean4export,
  author       = {{leanprover}},
  title        = {lean4export},
  year         = {2026},
  howpublished = {GitHub repository leanprover/lean4export, tag v4.34.0, commit 076e8e57707e813375e8f9da8bf989799ace9680 (2026-09-14)},
  url          = {https://github.com/leanprover/lean4export/tree/076e8e57707e813375e8f9da8bf989799ace9680},
  note         = {Author given as the owning GitHub organization}
}

@misc{nanoda-lib,
  author       = {ammkrn},
  title        = {nanoda\_lib},
  year         = {2026},
  howpublished = {GitHub repository ammkrn/nanoda\_lib, commit 3a2407216ee84a75f9e1aead6803d0578be06ae7 (2026-09-22)},
  url          = {https://github.com/ammkrn/nanoda_lib/tree/3a2407216ee84a75f9e1aead6803d0578be06ae7},
  note         = {Author given as the GitHub account name}
}

@misc{nanoda-issue-55,
  author       = {Neal McBurnett},
  title        = {Stack overflow, then ``index exceeds 31-bit capacity'' panic, in \texttt{whnf} / \texttt{try\_reduce\_nat} on a small set of declarations that {Lean}'s kernel checks in seconds},
  year         = {2026},
  howpublished = {nanoda\_lib issue \#55, opened 2026-10-15; comment 6293743601 (2026-10-20)},
  url          = {https://github.com/ammkrn/nanoda_lib/issues/55}
}

@misc{nanoda-issue-61,
  author       = {Neal McBurnett},
  title        = {Three openai/math configurations need a deeper stack on the current master than on the earlier one},
  year         = {2026},
  howpublished = {nanoda\_lib issue \#61, opened 2026-10-23; comment 6402528075 (2026-10-25)},
  url          = {https://github.com/ammkrn/nanoda_lib/issues/61}
}

@misc{nanoda-issue-62,
  author       = {Neal McBurnett},
  title        = {{OAI.SquareDifference.source\_ordered\_contraction} overflows the stack on the current master},
  year         = {2026},
  howpublished = {nanoda\_lib issue \#62, opened 2026-10-23},
  url          = {https://github.com/ammkrn/nanoda_lib/issues/62}
}

@misc{lean4,
  author       = {{leanprover}},
  title        = {Lean 4},
  year         = {2026},
  howpublished = {GitHub repository leanprover/lean4, version v4.34.1, commit 5045d0056413266e57c625dcd7c365b10e377c52 (2026-09-24)},
  url          = {https://github.com/leanprover/lean4/tree/5045d0056413266e57c625dcd7c365b10e377c52},
  note         = {Author given as the owning GitHub organization}
}

@misc{mathlib,
  author       = {{leanprover-community}},
  title        = {Mathlib},
  year         = {2026},
  howpublished = {GitHub repository leanprover-community/mathlib4, commit d13f23b723b8a846827a245b89c10fc7d3f11612 (2026-09-24)},
  url          = {https://github.com/leanprover-community/mathlib4/tree/d13f23b723b8a846827a245b89c10fc7d3f11612},
  note         = {Author given as the owning GitHub organization}
}

@article{fischler2005,
  author       = {S. Fischler},
  title        = {Interpolation on algebraic groups},
  journal      = {Compositio Mathematica},
  volume       = {141},
  number       = {4},
  pages        = {907--925},
  year         = {2005},
  doi          = {10.1112/S0010437X05001351},
  url          = {https://doi.org/10.1112/S0010437X05001351}
}

@misc{arxiv-2610-15483,
  author       = {William D. Banks},
  title        = {On the {OpenAI} proof that {Landau--Siegel} zeros do not exist},
  year         = {2026},
  month        = oct,
  howpublished = {arXiv:2610.15483 v1, 11 October 2026},
  doi          = {10.48550/arXiv.2610.15483},
  url          = {https://arxiv.org/abs/2610.15483}
}

@misc{bastounis2026,
  author       = {Alexander Bastounis and Fabian Circelli and Anders C. Hansen},
  title        = {{Navier-Stokes} lost in translation: Why {Lean} verification of {AI} autoformalisation does not guarantee correct natural language proofs},
  year         = {2026},
  month        = oct,
  howpublished = {arXiv:2610.08144 v1 [math.AP], 6 October 2026},
  url          = {https://arxiv.org/abs/2610.08144}
}

@misc{mcburnett-tooling,
  author       = {Neal McBurnett},
  title        = {openai-math-lean-tooling},
  year         = {2026},
  howpublished = {GitHub repository nealmcb/openai-math-lean-tooling, commit 1ca7ff2a0280760783ee2b198c0d6f2a1cfeaba4 (2026-10-25)},
  url          = {https://github.com/nealmcb/openai-math-lean-tooling/tree/1ca7ff2a0280760783ee2b198c0d6f2a1cfeaba4}
}

@misc{grwtsk-29,
  author       = {grwtsk},
  title        = {{[AUDIT.26]} Reproduce manuscript {PDFs} and bind paper statements to exact {Lean} declarations},
  year         = {2026},
  howpublished = {grwtsk/openai-math issue \#29, opened 2026-10-09; comment 6296359378 (2026-10-20)},
  url          = {https://github.com/grwtsk/openai-math/issues/29#issuecomment-6296359378},
  note         = {Author given as the GitHub account name}
}

@misc{grwtsk-40,
  author       = {grwtsk},
  title        = {{[AUDIT.35]} Independently audit the uniform {Landau--Siegel} real-zero gap},
  year         = {2026},
  howpublished = {grwtsk/openai-math issue \#40, opened 2026-10-09; comments 6087525965 (2026-10-09) and 6431288875 (2026-10-27 UTC)},
  url          = {https://github.com/grwtsk/openai-math/issues/40},
  note         = {Author given as the GitHub account name}
}

@misc{zenodo-23269528,
  author       = {Reilly, Joseph M.},
  title        = {Verification package for openai/math family 003, Uniform exclusion of {Landau--Siegel} zeros: comparator + nanoda replay, {Lean} formalization of the paper's {Lemma} 3, rerouted proof, exact small-{N} checks},
  year         = {2026},
  howpublished = {Zenodo, version reviewer-packet-v1, 2026-10-09},
  doi          = {10.5281/zenodo.23269528},
  url          = {https://doi.org/10.5281/zenodo.23269528}
}

@misc{zenodo-23499651,
  author       = {Reilly, Joseph M.},
  title        = {Verification package for openai/math family 003, Uniform exclusion of {Landau--Siegel} zeros: comparator + nanoda replay, {Lean} formalization of the paper's {Lemma} 3, rerouted proof, exact small-{N} checks (preliminary)},
  year         = {2026},
  howpublished = {Zenodo, version reviewer-packet-v2-preliminary, 2026-10-20},
  doi          = {10.5281/zenodo.23499651},
  url          = {https://doi.org/10.5281/zenodo.23499651}
}

@misc{zenodo-23523697,
  author       = {Reilly, Joseph M.},
  title        = {Verification package for openai/math family 003, Uniform exclusion of {Landau--Siegel} zeros: machine-checked complement to existing human write-ups (comparator + nanoda, {Lean} {Lemma} 3, explicit constant)},
  year         = {2026},
  howpublished = {Zenodo, version reviewer-packet-v3, 2026-10-21},
  doi          = {10.5281/zenodo.23523697},
  url          = {https://doi.org/10.5281/zenodo.23523697}
}

@misc{zenodo-23505836,
  author       = {Reilly, Joseph M.},
  title        = {Comparator and nanoda replay of the openai/math {Lean} corpus at fd4aeeb, with statement checks for family 003},
  year         = {2026},
  howpublished = {Zenodo, version corpus-replay-2026-10-20, 2026-10-20},
  doi          = {10.5281/zenodo.23505836},
  url          = {https://doi.org/10.5281/zenodo.23505836}
}

@misc{zenodo-23269527,
  author       = {Reilly, Joseph M.},
  title        = {Verification package for openai/math family 003, Uniform exclusion of {Landau--Siegel} zeros: machine-checked complement to existing human write-ups (comparator + nanoda, {Lean} {Lemma} 3, explicit constant)},
  year         = {2026},
  howpublished = {Zenodo concept DOI (all versions); resolves to the latest version, reviewer-packet-v3},
  doi          = {10.5281/zenodo.23269527},
  url          = {https://doi.org/10.5281/zenodo.23269527}
}
\appendix
\section{The three 7/8 challenge statements}\label{app:78-listings}

Listing~\ref{lst:78-challenges} quotes the statements of the QuasiRiemannHypothesis, DirichletSevenEighths and HeckeSevenEighths challenges at openai/math fd4aeeb.

\begin{listing}[tbp]
\caption{The 7/8 challenges at openai/math fd4aeeb: lean/ComparatorChallenges/QuasiRiemannHypothesis.lean:5-6 (sha256 065f8c9a\ldots), DirichletSevenEighths.lean:8-11 (sha256 8fb13ad9\ldots) and HeckeSevenEighths.lean:237-239 (sha256 cb5e404f\ldots).}\label{lst:78-challenges}
\begin{Verbatim}
theorem riemannZeta_ne_zero_of_seven_eighths_lt_re
    {s : ℂ} (hs : (7 / 8 : ℝ) < s.re) : riemannZeta s ≠ 0 := by
\end{Verbatim}
\begin{Verbatim}
theorem LFunction_ne_zero_of_seven_eighths_lt_re
    {q : ℕ} [NeZero q] (χ : DirichletCharacter ℂ q) {s : ℂ}
    (hs : (7 / 8 : ℝ) < s.re) (hpole : ¬ (χ = 1 ∧ s = 1)) :
    _root_.DirichletCharacter.LFunction χ s ≠ 0 := by
\end{Verbatim}
\begin{Verbatim}
theorem LFunction_ne_zero_of_seven_eighths_lt_re
    (χ : Character) {s : ℂ} (hs : (7 / 8 : ℝ) < s.re)
    (hpole : ¬ (χ.residue = 1 ∧ s = 1)) : LFunction χ s ≠ 0 := by sorry
\end{Verbatim}
\end{listing}

\section{Reasoning points for the three 7/8 challenges}\label{app:reasoning}

Tables~\ref{tab:points-QuasiRiemannHypothesis}--\ref{tab:points-HeckeSevenEighths} list the reasoning points behind the QuasiRiemannHypothesis, DirichletSevenEighths and HeckeSevenEighths readings, one ledger row per point; each is INFERRED and marked Read by J. Reilly, 2026-10-27: agree.

\begin{table}[!htbp]
\caption{Reasoning points behind the QuasiRiemannHypothesis reading. INFERRED; Read by J. Reilly, 2026-10-27: agree.}\label{tab:points-QuasiRiemannHypothesis}
\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.95}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}Xl@{}}
\toprule
point & finding \\
\midrule
quantifier order: 7/8 is a fixed literal & MATCH \\
hypotheses: only Re s > 7/8; no pole hypothesis & MATCH \\
conclusion: != 0 on the open half-plane Re s > 7/8; the paper excludes the boundary & MATCH \\
Mathlib meaning: riemannZeta is hurwitzZetaEven 0, the continuation, with a junk value at 1 & MATCH \\
edge case s = 1: Mathlib's riemannZeta 1 is a nonzero junk value, so the statement asserts a true fact about it and nothing about the pole, which the paper allows & MATCH \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[!htbp]
\caption{Reasoning points behind the DirichletSevenEighths reading. INFERRED; Read by J. Reilly, 2026-10-27: agree.}\label{tab:points-DirichletSevenEighths}
\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.95}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}Xl@{}}
\toprule
point & finding \\
\midrule
quantifier order: fixed 7/8, uniform over every q >= 1, chi and s & MATCH \\
hypotheses: any modulus q >= 1 and any character, imprimitive ones and q = 1 included, as in the paper's definition & MATCH \\
hypotheses: hpole excludes s = 1 only for the principal character mod q & MATCH \\
conclusion: != 0, strict half-plane & MATCH \\
Mathlib meaning: LFunction is the continuation; for q = 1 it is riemannZeta; for chi != 1 it is entire, so its value at s = 1 is genuine & MATCH \\
edge cases: imprimitive nonprincipal characters gain zeros only on Re s = 0; the principal pole at 1 is excluded by hpole & MATCH \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[!htbp]
\caption{Reasoning points behind the HeckeSevenEighths reading. INFERRED; Read by J. Reilly, 2026-10-27: agree.}\label{tab:points-HeckeSevenEighths}
\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.95}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}Xl@{}}
\toprule
point & finding \\
\midrule
quantifier order: fixed 7/8, every Character & MATCH \\
hypotheses: Character (nonzero modulus, MulChar on O/m trivial on units, zero on non-units) is exactly a ray class character mod m extended by zero, since O is a PID with 6 units & MATCH \\
hypotheses: imprimitive characters are included on both sides & MATCH \\
hypotheses: the auxiliary period does not matter (HeckeHolo.period\_indep) & MATCH \\
hypotheses: hpole excludes s = 1 for the principal character only & MATCH \\
conclusion: != 0, strict half-plane & MATCH \\
definitions: the lattice series for Re s > 1, holomorphy off \{0, 1\} and the norm formula fix the function in 7/8 < Re s <= 1 by the identity theorem & MATCH \\
identification: each nonzero ideal has exactly 6 generators; chi and the norm are unit-invariant; so (1/6) times the sum over alpha equals the sum over ideals (absolute convergence) & MATCH \\
the Dedekind factorization is not needed for this match (checked numerically only) & consistent \\
edge case s = 0 (outside the half-plane): a Gamma(0) = 0 junk value, no effect on the statement & MATCH \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}